%% file: c113_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\usepackage{helvet}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Exact jump support and mixing in KMS-symmetric spin-chain thermalization},pdfauthor={Mark Gladden},pdfsubject={C113; retained findings through DRE20 / BR12}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathcal E}
\newcommand{\JJ}{\mathfrak j}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\hs}[1]{\norm{#1}_{2,n}}
\newcommand{\Pend}{\Pi_{\mathrm{end}}}
\newcommand{\tcommon}{t_{\mathrm{common}}^{S=1}}
\newcommand{\tmix}{t_{\mathrm{mix}}^{S=1}}
\title{Exact jump support and mixing in\ KMS-symmetric spin-chain thermalization}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Exact detailed balance constrains the spatial support of complete Lindblad jump operators. We study finite spin chains with strict Kubo--Martin--Schwinger symmetry, allowing the required coherent correction to have unrestricted spatial support. For every transverse-field Ising chain with positive fields and couplings and every inverse temperature $\beta>0$, the smallest possible maximal jump width is $\lfloor n/2\rfloor+1$, both for nonzero dissipation and for primitive thermalization; one boundary-supported jump attains it. A conserved boundary control instead forces primitive noise to reach both endpoints, although onsite dephasing remains possible. Near this controlled target, every compatible generator obeys a unit-noise-strength mixing lower bound proportional to $(\tau+\varepsilon^2)^{-1}$, where $\tau$ is its intrinsic endpoint noise mass and $\varepsilon$ measures the target perturbation. No regularity of the generator choice is assumed. For $n\ge4$ with positive fields in both conditional Ising sectors, two conditional thermalizers and one weak bridge attain $\tau=\Theta(\varepsilon^2)$ and mixing time $\Theta(\varepsilon^{-2})$, without an independently subtractable faithful reset. These are exact-support and fixed-finite-volume rate statements, not efficient or fully local Gibbs-preparation guarantees.
\end{abstract}
\vspace{0.6em}]
\input{sections/introduction}
\input{sections/model}
\input{sections/scope_table}
\input{sections/ising}

\input{sections/control}
\input{sections/mixing}
\input{sections/construction}
\input{sections/discussion}
\clearpage\onecolumn\appendix
\numberwithin{equation}{section}
\input{appendices/support}
\input{appendices/ising_construction}
\input{appendices/controlled}
\input{appendices/mixing}
\input{appendices/three_jump}
\input{appendices/boundary_speed}
\input{sections/endmatter}

\par\medskip
\noindent\textbf{Later formal verification.} The headline Palomar registration and merged Lean Pool contribution for v0.5 cover the sharp Ising jump-width threshold in Theorem~1 and its three physical support results. The BR12 registration covers the conditional two-sector scalar-kernel and positive-gap result. The merged Lean Pool contribution also includes the finite-chain leakage bound in Eq.~(F.1) and the finite-site extension of Eq.~(F.4), with the stated last-site and single-jump assumptions. \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000018&version=1}{Palomar PALOMAR-2026-12-06-000018 v1}, \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000085&version=1}{Palomar PALOMAR-2026-12-06-000085 v1}, \href{https://github.com/LeanPool/lean-pool/pull/1197}{Lean Pool \#1197}.

\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}\label{sec:introduction}
How much of a spin chain must a thermalizing noise operator touch? A local target Hamiltonian need not have a local exact thermal reverse. Conversely, a jump can span the whole chain while carrying very little noise at distant endpoints. The first issue is algebraic feasibility; the second concerns the rate of relaxation. We connect them for strict Kubo--Martin--Schwinger (KMS) symmetry, using complete jump support and a representation-independent endpoint resource.

\paragraph{The setting and its nearest comparisons.}
Fagnola and Umanit\`a characterized KMS-symmetric generators through modularly related noise and a constrained coherent drift~\cite{fagnola}. Ding, Li, and Lin use that structure to construct exact Gibbs samplers and prove quasi-locality of the filtered jumps and drift~\cite{ding}. We use this characterization, rather than propose a new detailed-balance prescription. Our constraint is on the \emph{whole jump after thermal dressing}, not its seed, its individual Pauli summands, or a truncation of its tails. The coherent correction may have unrestricted spatial support, but its value is constrained by KMS symmetry.

This distinction matters for two adjacent no-go problems. Johnson, Ticozzi, and Viola study quasi-local frustration-free stabilization, with locality imposed on generator terms; their noncommuting Ising examples already require growing neighborhoods in small systems~\cite[Sec.~5.4.2]{jtv}. Boundary-thermalization results instead constrain dissipative and coherent bath corrections to the contact region~\cite{tupkary,carlen}. In particular, Carlen, Huse, and Lebowitz obtain a product-state restriction under an ergodic boundary dissipator when a stationary state commutes with the physical Hamiltonian~\cite{carlen}. Our target Hamiltonian specifies the Gibbs state; it is not the generator's coherent term, and that term need not remain at the boundary. The results below therefore do not circumvent those boundary-bath assumptions.

\paragraph{Exact support, then its dynamical cost.}
For a transverse-field Ising chain with positive fields and couplings, we prove that the minimum maximal jump width is exactly $\lfloor n/2\rfloor+1$. The same threshold governs nonzero dissipation and primitivity. The lower bound treats arbitrary complex jumps on arbitrary intervals, not just linear fermionic noise; a single boundary jump attains the bound and thermalizes the full spin algebra. Total positivity supplies the support obstruction, while interpolation and fixed-algebra modular invariance supply attainment.

Adding a conserved boundary spin separates the two minima: onsite dephasing is still possible, but primitive noise must reach both endpoints. Unequal conditional thermal responses give a quantitative form of this obstruction. They also imply that, near the controlled target, small endpoint noise and a small Hamiltonian perturbation force slow mixing after normalizing the \emph{entire} generator by its centered noise strength. This lower bound holds pointwise for every compatible noise choice, including discontinuous choices and arbitrary jump multiplicities. Two conditional Ising thermalizers and a weak bridge attain its joint order on a specified subclass.

\paragraph{What the rate statement adds.}
Neither a small jump count nor an inverse-square metastable time is itself new. Single filtered jumps are available in the Ding--Li--Lin framework; see also Leng, Jiang, and Lin, Eq.~(10) and Appendix~A.4.3~\cite{leng}. Macieszczak et al. derive second-order dissipative splitting for specified smoothly perturbed generator families~\cite{metastability}. General quantum bottleneck results also already constrain broad classes of samplers~\cite{gamarnik,rakovszky}. Our contribution is the \emph{endpoint-noise-to-Dirichlet-energy estimate} for the controlled target: strict KMS symmetry converts a mixed-block leakage margin into a bound of order $\tau+\varepsilon^2$, without differentiating the chosen generator. The matching construction uses the same resource and fixed finite target; it is not a chain-uniform mixing or implementation theorem.

Section~\ref{sec:model} fixes the conventions. Table~\ref{tab:scope} separates the hypotheses of the four main results. Theorems~\ref{thm:ising} and~\ref{thm:control} provide, respectively, the conditional thermalizers and the endpoint obstruction used in Theorem~\ref{thm:upper}; Theorem~\ref{thm:mixing} supplies its matching lower bound. The appendices contain the complete analytic estimates. A separate reproducibility supplement records the finite diagnostics and the precisely limited formal coverage.

%% file: sections/model.tex
\section{Model, locality, and normalization}\label{sec:model}
Let $H=H^\dagger$ act on $n$ qubits, $d=2^n$, and let
\begin{equation}\label{eq:gibbs}
M=e^{-\beta H/2},\qquad \rho=\frac{M^2}{\Tr M^2},\qquad \beta>0.
\end{equation}
The Schr\"odinger generator and its Heisenberg adjoint are
\begin{equation}\label{eq:gksl}
\begin{split}
\LL(\sigma)&=-i[B,\sigma]+\sum_a\left(L_a\sigma L_a^\dagger-\tfrac12\{L_a^\dagger L_a,\sigma\}\right),\\
G&=\LL^\dagger,\qquad B=B^\dagger.
\end{split}
\end{equation}
We use \emph{strict global KMS symmetry}: $G$ is self-adjoint for
\begin{equation}\label{eq:kmsinner}
\langle A,C\rangle_\rho=\Tr(\rho^{1/2}A^\dagger\rho^{1/2}C).
\end{equation}
Equivalently, $\LL=\Gamma_M\LL^\dagger\Gamma_M^{-1}$, where $\Gamma_M(A)=MAM$. No independent antisymmetric Hamiltonian term may be added. The target Hamiltonian $H$ fixes the equilibrium state, whereas $B$ generates coherent motion. Their roles differ: $B$ need not equal $H$ or be local. ``Unrestricted'' will always refer to its spatial support, not to an independently tunable Hamiltonian drive.

Jumps are centered by their ordinary trace, with the standard compensating change of $B$. This preserves their spatial supports. A jump has interval width at most $k$ when the smallest spin interval supporting the \emph{whole operator} has at most $k$ sites. For example, $X_1+X_n$ and $X_1X_n$ both have interval width $n$, although the former is a sum of onsite terms and the latter acts nontrivially at only two sites. These are support examples, not assertions of KMS compatibility. Splitting a coherent sum into separate jumps generally changes the dissipator. Arbitrary overlaps, complex coefficients, and jump multiplicities are allowed. A generator is primitive when every initial spin state converges to the unique faithful state $\rho$; an even-fermion or covariance-sector calculation alone does not establish this.

Write $\hs A^2=d^{-1}\Tr A^\dagger A$ and use $\norm{A}$ for operator norm. The subscript $\mathrm{HS}$ will denote the unnormalized Hilbert--Schmidt norm. Write $\EE_j$ for normalized partial trace at site $j$ followed by insertion of its identity. The centered noise strength is
\begin{equation}\label{eq:strength}
S=\sum_a\hs{L_a}^2.
\end{equation}
All normalized dynamical statements use $\LL/S$, including its coherent term. For $S>0$, define
\begin{equation}\label{eq:mixdef}
\tmix(\alpha)=\inf\bigl\{t\ge0:\sup_\sigma
\norm{e^{t\LL/S}(\sigma)-\rho}_1\le\alpha\bigr\}.
\end{equation}
The supremum is over spin density matrices. For $\tcommon(\alpha)$, replace $\rho$ in this definition by a density matrix $\omega$ and take the infimum over $\omega$ as well. Thus a single $\omega$ must work for every input at the indicated time. The trace norm has no factor $1/2$; an empty admissible set gives infinite time. In particular, $\tcommon\le\tmix$.

\subsection{Established KMS structure}
The antilinear involution
\begin{equation}\label{eq:reverse}
\JJ_M(A)=MA^\dagger M^{-1}
\end{equation}
is the noise reverse. Let $\Phi(\sigma)=\sum_a L_a\sigma L_a^\dagger$ be the centered completely positive noise map. Strict KMS symmetry is equivalent to two conditions: replacing every $L_a$ by $\JJ_M(L_a)$ leaves $\Phi$ unchanged, and, after fixing the scalar gauge of $B$,
\begin{equation}\label{eq:sylvester}
BM+MB=\frac{i}{2}[Q,M],\qquad Q=\sum_aL_a^\dagger L_a.
\end{equation}
The latter condition is \emph{necessary for an arbitrary centered KMS jump list}, not only sufficient for a particular construction. The equation has a unique Hermitian solution. Other scalar choices of $B$ give the same generator, though not the same representative in~\eqref{eq:sylvester}. Equivalently, the canonical choice is
\begin{equation}\label{eq:tanh}
B=\frac{i}{2}\tanh\!\left(\frac{\beta}{4}\ad_H\right)(Q).
\end{equation}
These are the finite-dimensional KMS structure of Fagnola--Umanit\`a, Theorem~18~\cite{fagnola}, and Ding--Li--Lin, Lemma~9, Theorem~10 and Eqs.~(2.32)--(2.33)~\cite{ding}.

For clarity, the drift necessity follows directly once the centered CP maps agree. Put $C=-iB-Q/2$. Equality with the KMS reverse leaves a drift difference $D\sigma+\sigma D^\dagger=0$, where $D=C-MC^\dagger M^{-1}$. This implies $D=i\eta I$ for a real scalar $\eta$. Multiplying by $M$ and shifting $B$ by $\eta I/2$ gives~\eqref{eq:sylvester}. This is the necessity used in the mixing bound.

We call a jump \emph{self-reversed} when $\JJ_M(L)=L$. Such jumps automatically satisfy the CP condition and hence admit the canonical completion. Self-reversal does not mean $[H,L]=0$, or invariance under the modular group $A\mapsto\rho^{it}A\rho^{-it}$.

A useful consequence is cancellation-free. Let $J(\LL)$ be the unnormalized Choi matrix and $P_0$ the orthogonal projection onto traceless vectorized operators. Then
\begin{equation}\label{eq:choi}
\mathsf K(\LL)=\frac1dP_0J(\LL)P_0
=\sum_a|L_a\rangle_2\langle L_a|_2,
\end{equation}
where $|A\rangle_2=\operatorname{vec}(A)/\sqrt d$. The compression removes both coherent and anticommutator drifts. In particular, $S=\Tr\mathsf K(\LL)$ is independent of the centered GKSL representation. If every jump has width at most $k$, projection onto Pauli strings of interval hull greater than $k$ annihilates the original covariance. KMS symmetry equates it to the reversed covariance, so
\begin{equation}\label{eq:no-cancel}
\sum_a|\Pi_{>k}\JJ_M(L_a)\rangle_2
\langle\Pi_{>k}\JJ_M(L_a)|_2=0.
\end{equation}
Each term is positive. Thus every reversed forbidden tail vanishes separately; adding overlapping channels cannot cancel such tails.

%% file: sections/scope_table.tex
\begin{table*}[t]
\caption{Exact support and normalized mixing are different resources. Every row assumes strict global KMS symmetry; the coherent correction has unrestricted spatial support but is fixed by the KMS condition. Times refer to the entire generator divided by centered noise strength $S$. Constants in the mixing rows depend on the fixed finite target and temperature.}\label{tab:scope}
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Target and additional hypotheses & Noise condition or construction & Conclusion \\
\midrule
Sharp threshold, Thm.~\ref{thm:ising} & Positive transverse-field Ising chain; $n\ge2$, $\beta>0$ & Arbitrary complete interval jumps; one boundary jump attains the optimum & $k_{\mathrm{nz}}=k_{\mathrm{prim}}=\lfloor n/2\rfloor+1$ \\
\addlinespace
Controlled target, Thm.~\ref{thm:control} & $H_0$ in~\eqref{eq:controlled}; conserved $Z_n$; $h_j,J_j,\lambda>0$ & Every proper-interval representation preserves the control & $k_{\mathrm{nz}}=1$, $k_{\mathrm{prim}}=n$ \\
\addlinespace
Mixing obstruction, Thm.~\ref{thm:mixing} & $H_0+\varepsilon V$; fixed Hermitian $V$; sufficiently small $|\varepsilon|$; $0<\alpha<1/2$ & Any noise choice with $S>0$; intrinsic endpoint mass $\tau=T/S$ & $\begin{gathered}t_{\mathrm{common}}^{S=1}(\alpha)\ge\\ \dfrac{c_*}{\tau+\varepsilon^2}\log\dfrac1{2\alpha}\end{gathered}$ \\
\addlinespace
Matching construction, Thm.~\ref{thm:upper} & Same controlled target; $n\ge4$, $h_m>\lambda$; $|\varepsilon|\le\varepsilon_*$, $\varepsilon^2\le a\le a_{\max}\le1$, $a>0$ & Two conditional base jumps and one weak bridge; no independent faithful reset & $\begin{gathered}\tau=\Theta(a),\\t_{\mathrm{mix}}^{S=1}(\alpha)=\Theta(a^{-1})\end{gathered}$ \\
\bottomrule
\end{tabularx}
\end{table*}

%% file: sections/ising.tex
\section{A sharp Ising jump-width threshold}\label{sec:ising}
Consider the transverse-field Ising chain with positive fields and couplings
\begin{equation}\label{eq:ising}
H_{\mathrm I}=-\sum_{j=1}^nh_jZ_j-\sum_{j=1}^{n-1}J_jX_jX_{j+1},
\qquad h_j,J_j>0.
\end{equation}
For a target $H$, let $k_{\mathrm{nz}}(H,\beta)$ be the minimum maximal jump width among strict-KMS generators with $S>0$, and let $k_{\mathrm{prim}}$ impose primitivity as well. Both minima range over generators and over all their GKSL representations; the maximal width of one chosen jump list need not be representation invariant.

\begin{theorem}[Sharp Ising threshold]\label{thm:ising}
For every $n\ge2$, every target~\eqref{eq:ising}, and every $\beta>0$,
\begin{equation}\label{eq:threshold}
k_{\mathrm{nz}}(H_{\mathrm I},\beta)
=k_{\mathrm{prim}}(H_{\mathrm I},\beta)
=\lfloor n/2\rfloor+1.
\end{equation}
More precisely, when $n\ge2k$, every traceless complex operator $A$ supported on any $k$-site interval satisfies
\begin{equation}\label{eq:injectivity}
\Pi_{>k}MAM^{-1}=0\quad\Longrightarrow\quad A=0.
\end{equation}
For every integer $n/2<k\le n$, one centered, self-reversed linear-Majorana jump supported on the leftmost $k$ sites has a primitive canonical completion. It can be normalized so that
\begin{equation}\label{eq:carjump}
\hs l^2=1,\qquad \{l,l^\dagger\}=2I,\qquad \norm l\le\sqrt2.
\end{equation}
Reflection gives a right-boundary construction.
\end{theorem}

\paragraph{Support mechanism.}
Introduce Jordan--Wigner Majoranas
\begin{equation}\label{eq:majoranas}
c_{2j-1}=Z_1\cdots Z_{j-1}X_j,\qquad
c_{2j}=Z_1\cdots Z_{j-1}Y_j.
\end{equation}
The thermal conjugation on their coefficient space is a diagonal gauge of $E=e^{\mathsf A}$, where $\mathsf A$ is a real Jacobi matrix with zero diagonal and alternating positive edges $\beta h_j,\beta J_j$. Every ordered minor of $E$ is positive. This is classical total-positivity theory~\cite{schwarz}; Appendix~\ref{app:support} gives the compound-matrix argument and then the spin-support step.

The latter step matters. An odd local spin operator in an interior interval carries the Jordan--Wigner prefix to its left. Discarding that prefix would replace physical spin support by fermionic support and would not prove~\eqref{eq:injectivity}. Alternating-form contraction handles the even sectors; Schur-complement minors handle the prefixed odd sectors. All complex coefficients, including coefficients chosen as functions of temperature, are covered. Apply the injectivity statement to $L_a^\dagger$, which has the same support as $L_a$. Equation~\eqref{eq:no-cancel} then proves the lower bound in~\eqref{eq:threshold}.

\paragraph{Attainment and the full spin algebra.}
For a boundary interval, the compatible one-particle space has complex dimension $4k-2n$ when $k>n/2$. A real form fixed by $\JJ_M$ contains a vector with nonzero coefficient in every thermal mode. The proof reduces this assertion to interpolation in the exponential-polynomial space $f(x)+e^{-x}g(x)$, with $\deg f,\deg g<2k$. Its zero-count property is standard extended-Chebyshev theory~\cite{aldaz}; the needed elementary argument is supplied in Appendix~\ref{app:ising-construction}.

The fixed algebra of a finite-dimensional semigroup with a faithful stationary state, and its commutant, are invariant under the modular group~\cite{jtv}. The commutant contains every modular translate of the chosen jump. Since all its thermal mode coefficients are nonzero, these translates span all Majoranas and hence generate the full matrix algebra. The fixed algebra is therefore scalar. KMS self-adjointness then gives convergence of all spin states. This use of the full algebra avoids relying only on Gaussian or even-sector relaxation; the broader quadratic/linear-noise framework is established in Refs.~\cite{prosen,barthel}.

\begin{corollary}[Generic half-chain necessity]\label{cor:generic-half}
At each fixed finite $n$ and fixed $\beta>0$, an open dense, full-Lebesgue-measure subset of the real nearest-neighbor Hamiltonian coefficient space has no nonzero strict-KMS dissipator whose complete jumps all have width at most $\lfloor n/2\rfloor$.
\end{corollary}
Indeed, the finitely many injectivity Gram determinants are real analytic in the Hamiltonian coefficients and are nonzero at~\eqref{eq:ising}. Their zero sets have empty interior and measure zero~\cite{mityagin}. This is a fixed-temperature generic \emph{necessity} statement. It does not establish generic attainment, or one exceptional set valid simultaneously for all temperatures.

The boundary construction is not a fast preparation theorem. The retained coherent-locality estimate gives an exponentially growing lower mixing-time bound for this architecture when the uncontacted distance grows and $\beta\max_jJ_j$ stays bounded; Appendix~\ref{app:boundary-speed} records the explicit estimate. Neither this bound nor~\eqref{eq:threshold} constrains every possible arrangement of larger jumps.

%% file: sections/control.tex
\section{A conserved boundary control forces full-chain noise}\label{sec:control}
Let $n=m+1\ge2$ and consider
\begin{equation}\label{eq:controlled}
\begin{split}
H_0={}&-\sum_{j=1}^{m}h_jZ_j-\sum_{j=1}^{m-1}J_jX_jX_{j+1}\\
&-bZ_n-\lambda Z_mZ_n,
\end{split}
\end{equation}
where $h_j,J_j,\lambda>0$ and $b\in\R$. The boundary spin $Z_n$ is conserved. Its sectors see conditional Ising chains with last fields $h_m\pm\lambda$. The next theorem does \emph{not} require $h_m>\lambda$. For $n\ge3$ the connected target is noncommuting; the final $ZZ$ term is nonquadratic in the fixed Jordan--Wigner representation. No general nonintegrability claim is needed.

\begin{theorem}[Controlled full-chain obstruction]\label{thm:control}
For every target~\eqref{eq:controlled} and every $\beta>0$, a strict-KMS generator whose complete jumps all have proper interval hull satisfies
\begin{equation}\label{eq:sector-conserve}
[L_a,Z_n]=[B,Z_n]=0\quad\text{for every }a.
\end{equation}
It is not primitive. Consequently,
\begin{equation}\label{eq:control-threshold}
k_{\mathrm{prim}}(H_0,\beta)=n,
\qquad k_{\mathrm{nz}}(H_0,\beta)=1.
\end{equation}
In any primitive representation, at least one jump has a control-changing component reaching both endpoints.
\end{theorem}
The two minima differ: the jump $Z_n$ gives compatible onsite dephasing, while a full Gibbs reset supplies a primitive full-chain upper bound. The theorem does not say that every control-changing jump is global; a local seed and a global modular partner can coexist in one representation.

\begin{figure*}[t]
\centering\input{figures/controlled_architecture}
\caption{Geometry and mechanism of the controlled construction at $\varepsilon=0$, illustrated for $n=8$ and $m=7$. Left: the last bond is $ZZ$, so $Z_n$ is conserved. For $n\ge4$ and $h_m>\lambda$, each conditional bulk chain admits a right-boundary jump on $k=\lfloor m/2\rfloor+1$ sites; $J_\pm=l_\pm\otimes P_\pm$ then have proper interval support $[m-k+1,n]$. Right: these two jumps thermalize within sectors but preserve their weights. The self-reversed bridge $K(0)$ changes sector and necessarily has a nonzero endpoint component. Its dissipative weight is $a$. The rate annotation is the fixed-target conclusion of Theorem~\ref{thm:upper}. For $\varepsilon\ne0$, the final dressed jumps need not retain the displayed proper supports. The coherent correction is not depicted and is not required to be local.}\label{fig:architecture}
\end{figure*}

\subsection{Unequal conditional thermal responses}
Write $P_s=(I+sZ_n)/2$ and $M_0=M_+\oplus M_-$, including the scalar sector weights in $M_s$. On the bulk, put
\begin{equation}\label{eq:response}
c=X_1,\qquad d_s=M_s^{-1}cM_s,\qquad
\{c,d_s\}=2r_sI.
\end{equation}
A Majorana calculation identifies $r_s=(e^{\mathsf A_s})_{11}$, where $\mathsf A_s$ is a Jacobi matrix whose last edge is $\beta(h_m+s\lambda)$. A closed walk on a path uses each edge an even number of times. Since
$(h_m+\lambda)^2-(h_m-\lambda)^2=4h_m\lambda>0$,
\begin{equation}\label{eq:walk-margin}
\begin{split}
\Delta:=r_+-r_-&\ge d_m>0,\\
d_m&=\frac{4h_m\lambda\beta^{4m-2}}{(4m-2)!}
\prod_{j<m}h_j^2J_j^2.
\end{split}
\end{equation}
The shortest walk reaching the terminal edge and returning gives the displayed positive contribution. This remains valid if the minus-sector terminal field is negative or zero.

Suppose $A$ omits site 1 and put $Y=M_+AM_-^{-1}$. Then $[A,c]=0$ and
\begin{equation}\label{eq:intertwiner}
\begin{split}
R_A&=d_+A-Ad_-=M_+^{-1}[c,Y]M_-,\\
cR_A+R_Ac&=2\Delta A.
\end{split}
\end{equation}
Thus $Y$ cannot also omit site 1 unless $A=0$. More quantitatively,
\begin{equation}\label{eq:mixed-margin}
\norm{(I-\EE_1)Y}_2
\ge\frac{\Delta\norm A_2}
{2\norm{M_+^{-1}}\norm{M_-}},
\end{equation}
Here $\EE_1$ is the conditional expectation from Section~\ref{sec:model}, and $\|\cdot\|_2$ is the unnormalized Hilbert--Schmidt norm on the $m$-spin bulk. The common factor $2^{-m/2}$ for the normalized bulk norm cancels. The reversed block orientation has the same conclusion.

A proper interval jump touching the control omits site 1. Its control-changing part therefore has a forbidden reversed endpoint tail unless it vanishes. Positivity in~\eqref{eq:no-cancel} excludes all such parts. With $P=P_+$, the remaining noise commutes with $P$, so $G(P)=i[B,P]$. Because $[\rho,P]=0$, its KMS energy is zero. Self-adjoint nonpositivity of $G$ forces $G(P)=0$, proving~\eqref{eq:sector-conserve}. Appendix~\ref{app:controlled} gives the quantitative and generic extensions.

\begin{corollary}[Genericity within the control symmetry]\label{cor:control-generic}
At fixed finite $n$ and fixed $\beta>0$, the full-chain primitive obstruction holds on an open dense, full-measure subset of the real nearest-neighbor Hamiltonians satisfying $[H,Z_n]=0$.
\end{corollary}
The symmetry class is essential. This does not assert generic full-chain necessity in the unrestricted coefficient space.

\subsection{An exact-support discontinuity near a classical chain}
For $n\ge4$, replace each bulk interaction in~\eqref{eq:controlled} by
\begin{equation}\label{eq:classical-path}
-J_j\bigl[(1-t)Z_jZ_{j+1}+tX_jX_{j+1}\bigr],
\end{equation}
keeping the fields and control coupling fixed. At $t=0$, a classical heat-bath construction has primitive strict-KMS jumps of width at most three. Local reversible heat-bath dynamics for commuting targets are established~\cite{kastoryano}; the direct spin construction is recalled in Appendix~\ref{app:controlled}.

At $t=1$ the mixed-block leakage maps are injective by Theorem~\ref{thm:control}. Their analytic Gram determinants are therefore not identically zero along the path. For each fixed $n,\beta$, they are nonzero for all sufficiently small $t>0$. Hence the minimum primitive width is $n$ there, although the change in each bulk bond is at most $2tJ_j$ in operator norm. This is a discontinuity of \emph{exact support}, not a thermodynamic phase transition or a lower bound on the size of approximate tails. The admissible interval in $t$ is not uniform in chain length.

%% file: figures/controlled_architecture.tex
\begin{tikzpicture}[x=0.95cm,y=0.70cm,font=\small,>=Latex]
\definecolor{chainink}{rgb}{0.12,0.27,0.40}
\node[anchor=west,font=\small\bfseries] at (-0.2,1.65) {(a) Physical support at $\varepsilon=0$};
\fill[blue!6] (2.6,-0.46) rectangle (7.42,0.47);
\draw[chainink,thick] (0,0)--(6,0);
\draw[black,densely dashed,thick] (6,0)--(7,0);
\foreach \i in {0,...,6}{\node[circle,draw=chainink,fill=white,inner sep=2.1pt] at (\i,0) {};}
\node[rectangle,draw,fill=white,inner sep=2.7pt] at (7,0) {};
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/6,6/7,7/8}{\node[font=\scriptsize,below] at (\i,-.12) {$\j$};}
\node[above] at (2.5,.12) {bulk $XX$ bonds};
\node[above] at (6.5,.12) {$ZZ$};
\node[align=center,anchor=north] at (5,-.85) {support of $J_\pm$: $[4,8]$\\right bulk boundary and control};
\draw[chainink,thick] (0,-2.15)--(7,-2.15);
\draw[chainink,thick] (0,-2.03)--(0,-2.27) (7,-2.03)--(7,-2.27);
\node[below,align=center] at (3.5,-2.30) {$K(0)$: nonzero component at both endpoints};
\node[anchor=west,font=\small\bfseries] at (8.25,1.65) {(b) Conditional relaxation and weak bridge};
\node[draw=chainink,rounded corners=2pt,fill=blue!4,minimum width=2.3cm,minimum height=1.15cm,align=center] (plus) at (10.15,.1) {$Z_n=+1$\\[2pt]last field $h_m+\lambda$};
\node[draw=chainink,rounded corners=2pt,fill=blue!4,minimum width=2.3cm,minimum height=1.15cm,align=center] (minus) at (14.55,.1) {$Z_n=-1$\\[2pt]last field $h_m-\lambda$};
\draw[<->,thick] (plus.east)--node[above,font=\small] {weight $a$} (minus.west);
\node[align=center] at (12.35,-1.65) {base jumps relax each sector;\\the weak bridge changes sector weights};
\node[draw=chainink!50,densely dotted,rounded corners=2pt,inner sep=5pt,align=center] at (12.35,-3.20) {$\tau=\Theta(a),\qquad t_{\mathrm{mix}}^{S=1}=\Theta(a^{-1})$\\[2pt]for $0<a\le1$, $\varepsilon^2\le a$, small $|\varepsilon|$};
\end{tikzpicture}

%% file: sections/mixing.tex
\section{Endpoint noise bounds the mixing rate}\label{sec:mixing}
Keep $H_0$ fixed as in~\eqref{eq:controlled}, let $V=V^\dagger$ be fixed, and set
\begin{equation}\label{eq:perturbation}
H_\varepsilon=H_0+\varepsilon V.
\end{equation}
A nearest-neighbor $V$ preserves the target geometry; $V=-X_n$ breaks the named control symmetry for $\varepsilon\ne0$. No assumption is made about how a compatible generator is chosen as $\varepsilon$ varies.

Define the endpoint projection and noise mass by
\begin{equation}\label{eq:tau}
\begin{gathered}
\Pend=(I-\EE_1)(I-\EE_n),\qquad \tau=T/S,\\
T=\sum_a\hs{\Pend L_a}^2.
\end{gathered}
\end{equation}
This projection retains Pauli components nonidentity at \emph{both} endpoints. If $P_{\mathrm{end}}$ is the corresponding vectorized projector, then $T=\Tr(P_{\mathrm{end}}\mathsf K(\LL))$, so $0\le\tau\le1$. The quantity $T$ is an intrinsic part of the centered noise covariance, invariant under Kraus isometries and scalar jump gauges. If $\Phi$ and $\Psi$ are centered CP noise maps,
\begin{equation}\label{eq:tail-stable}
|T(\Phi)-T(\Psi)|\le\norm{\Phi-\Psi}_\diamond.
\end{equation}
Indeed, their Choi difference divided by $d$ is the output on a normalized maximally entangled input, and compression by the endpoint projector has norm one. This is standard completely bounded norm reasoning~\cite{watrous}.

Every proper-interval representation has $T=0$, but the converse is false. A coherent sum of operators near opposite ends can have full interval hull and zero endpoint projection. For example, $\Pend(X_1+X_n)=0$ whereas $\Pend(X_1X_n)=X_1X_n$. In particular a nearest-neighbor Hamiltonian on $n\ge3$ generally has full hull but $\Pend H=0$. Thus $T$ is neither the total strength of full-hull jumps nor a count of such jumps.

\begin{theorem}[Uniform endpoint-noise bottleneck]\label{thm:mixing}
For each fixed finite $n$, $\beta>0$, target~\eqref{eq:controlled}, and Hermitian $V$, there are $c_*>0$ and $\varepsilon_{\mathrm{mix}}>0$ such that every strict-KMS generator for $H_\varepsilon$ with $S>0$ obeys
\begin{equation}\label{eq:lower}
\tcommon(\alpha)\ge
\frac{c_*}{\tau+\varepsilon^2}\log\frac1{2\alpha},
\quad
\begin{gathered}|\varepsilon|\le\varepsilon_{\mathrm{mix}},\\0<\alpha<\tfrac12.
\end{gathered}
\end{equation}
The constants do not depend on the noise choice or its multiplicity. A zero denominator means no common-state convergence. The same lower bound applies to Gibbs mixing. All constants are finite-volume constants.
\end{theorem}
For a hypothetical primitive sampler made entirely of proper-interval jumps, $\tau=0$ and the lower time scale is $\varepsilon^{-2}$. This does not prove that such a sampler exists after symmetry breaking. Nor does it extend the exact full-support theorem to arbitrary perturbations.

\subsection{From endpoint tails to sector motion}
Let $P=(I+Z_n)/2$ and put
\begin{equation}\label{eq:F}
F=\sum_a\hs{[P,L_a]}^2.
\end{equation}
The conditional response gives an explicit $s_0>0$ controlling the leakage of every control-changing input that omits site 1. Modular continuity and KMS closure of the noise then imply
\begin{equation}\label{eq:flip-bound}
\sqrt{F/S}\le A_0\sqrt\tau+a_0|\varepsilon|=:g,
\end{equation}
with target-dependent constants. This is proved by splitting each control-changing component into a part omitting site 1 and an endpoint part, then applying the triangle inequality across the entire jump list. No local CP component has to be subtracted, and no regular choice of jumps is used.

Strict KMS also constrains coherent sector motion. The necessity of~\eqref{eq:sylvester} for arbitrary centered lists gives
\begin{equation}\label{eq:GPbound}
\norm{G(P)}\le dS\bigl(u_0g+2b_0|\varepsilon|\bigr).
\end{equation}
Allowing a freely chosen antisymmetric Hamiltonian would invalidate this step.

\subsection{The KMS metric and physical input states}
Write $\widehat M=\rho_\varepsilon^{1/2}$ and define
\begin{equation}\label{eq:variance}
\begin{split}
p&=\Tr(\rho_\varepsilon P),\qquad
I_\varepsilon=\tfrac12\norm{[\widehat M,P]}_{\mathrm{HS}}^2,\\
v_\varepsilon&=p(1-p)-I_\varepsilon,\qquad
\chi_\varepsilon=\frac{v_\varepsilon}{p(1-p)}.
\end{split}
\end{equation}
Here HS is the \emph{unnormalized} Hilbert--Schmidt norm. A Duhamel estimate gives $\norm{[\widehat M,P]}_{\mathrm{HS}}\le c_0|\varepsilon|$. Stationarity supplies a GNS commutator-square identity, while~\eqref{eq:GPbound} controls its difference from the KMS energy. Consequently,
\begin{equation}\label{eq:energy}
\frac{-\langle P,G(P)\rangle_{\rho_\varepsilon}}{S}
\le d\left[\frac{g^2}{2}+c_0|\varepsilon|(u_0g+2b_0|\varepsilon|)\right]
=:D_\varepsilon(\tau).
\end{equation}
The metric mismatch is first order, but it multiplies a first-order drift. This retains a quadratic bound instead of losing an order in $\varepsilon$.

The states
\begin{equation}\label{eq:physical-states}
\sigma_+=\frac{\widehat M P\widehat M}{p},\qquad
\sigma_-=\frac{\widehat M(I-P)\widehat M}{1-p}
\end{equation}
are genuine positive unit-trace inputs even when $[\rho_\varepsilon,P]\ne0$. The same sandwiched-Gibbs state construction appears in the conductance argument of Gamarnik, Kiani, and Zlokapa~\cite[Eq.~(42)]{gamarnik}; here it is paired with the endpoint-dependent energy estimate. Spectral Jensen for the KMS-self-adjoint generator yields, for $\alpha<\chi_\varepsilon$,
\begin{equation}\label{eq:sharp-lower}
\tcommon(\alpha)\ge
\frac{v_\varepsilon}{D_\varepsilon(\tau)}
\log\frac{\chi_\varepsilon}{\alpha}.
\end{equation}
A primitive generator also satisfies
$\gap(\LL/S)\le D_\varepsilon(\tau)/v_\varepsilon$.
For sufficiently small $|\varepsilon|$, $v_\varepsilon$ stays positive, $\chi_\varepsilon\ge1/2$, and $D_\varepsilon(\tau)\le C_*(\tau+\varepsilon^2)$. This proves Theorem~\ref{thm:mixing}. Appendix~\ref{app:mixing} supplies every constant and the trace-norm argument, including the full-generator normalization.

%% file: sections/construction.tex
\section{Three jumps attain the joint rate}\label{sec:construction}
For the construction, impose the additional hypotheses
\begin{equation}\label{eq:upper-extra}
n=m+1\ge4,\qquad h_m>\lambda.
\end{equation}
Both conditional Ising chains then have positive fields. Also, $n\ge4$ ensures that a conditional boundary jump together with the control still omits site 1; see Figure~\ref{fig:architecture}. This restriction is not needed in Theorems~\ref{thm:control} and~\ref{thm:mixing}.

\begin{theorem}[Three-jump attainment]\label{thm:upper}
Fix the target, temperature, and perturbation in Theorem~\ref{thm:mixing}, with~\eqref{eq:upper-extra}. There is $\varepsilon_*>0$ and a three-jump strict-KMS primitive family for every $|\varepsilon|\le\varepsilon_*$ and $0<a\le1$. Its centered strength satisfies $1/2\le S\le3$. At any fixed $0<\alpha<1/2$, throughout $\varepsilon^2\le a\le a_{\max}\le1$,
\begin{equation}\label{eq:matching}
\tau(\varepsilon,a)=\Theta(a),\qquad
\tmix(\alpha)=\Theta(a^{-1}).
\end{equation}
In particular, for $a=\varepsilon^2$ and $\varepsilon\ne0$,
\begin{equation}\label{eq:inverse-square}
\tau=\Theta(\varepsilon^2),\qquad
\tmix(\alpha)=\Theta(\varepsilon^{-2}).
\end{equation}
The generator contains no positive-rate independent faithful-reset component in any GKSL representation: it cannot be written as $\LL=r\mathcal R_\omega+\LL_{\mathrm{other}}$ with $r>0$, faithful $\omega$, and $\LL_{\mathrm{other}}$ GKSL, where $\mathcal R_\omega(\sigma)=\omega\Tr\sigma-\sigma$. The constants depend on the fixed finite target and accuracy, not on small $\varepsilon,a$ in the displayed region.
\end{theorem}

\subsection{Construction}
Let $k=\lfloor m/2\rfloor+1$. Apply Theorem~\ref{thm:ising} to each conditional bulk Hamiltonian, using the right-boundary construction, and choose normalized jumps $l_+,l_-$. Put
\begin{equation}\label{eq:sectorjumps}
J_s=l_s\otimes P_s,\qquad s\in\{+,-\}.
\end{equation}
Each $J_s$ is centered, self-reversed under $\JJ_{M_0}$, and supported in $[m-k+1,n]$, a proper interval omitting site 1. Its normalized squared Hilbert--Schmidt norm is $1/2$.

Choose a preliminary radius $\bar\varepsilon>0$, and set
\begin{equation}\label{eq:bridge-normalization}
K_H=\norm{H_0}+\bar\varepsilon\norm V,\qquad
R_b=e^{\beta K_H},\qquad \Lambda=(1+R_b)/2.
\end{equation}
With $M_\varepsilon=e^{-\beta H_\varepsilon/2}$, define
\begin{equation}\label{eq:three-jumps}
\begin{split}
N_s(\varepsilon)&=\tfrac12\bigl(J_s+\JJ_{M_\varepsilon}(J_s)\bigr),\\
K(\varepsilon)&=\frac{X_n+\JJ_{M_\varepsilon}(X_n)}{2\Lambda}.
\end{split}
\end{equation}
The three jumps are $N_+(\varepsilon)$, $N_-(\varepsilon)$, and $\sqrt a\,K(\varepsilon)$. They are centered and self-reversed, $\norm{K(\varepsilon)}\le1$, and~\eqref{eq:sylvester} completes them. The two base channels and the bridge separately define KMS generators for the same state, with
$B=B_{\mathrm{base}}+aB_{\mathrm{bridge}}$.

\subsection{The gap comparison is uniform in the bridge weight}
At $\varepsilon=0$, the base fixed algebra is exactly $\spanop\{P_+,P_-\}$. Conditional primitivity controls its diagonal blocks. To exclude a noiseless off-diagonal block $A$, commutation with $J_+$ and $J_+^\dagger$ gives $l_+A=l_+^\dagger A=0$. The identity $\{l_+,l_+^\dagger\}=2I$ forces $A=0$.

The bridge has nonzero sector-changing blocks: before division by $\Lambda$, they are
$\tfrac12(I+M_+M_-^{-1})$ and $\tfrac12(I+M_-M_+^{-1})$.
Each is invertible because the product of positive matrices is similar to a positive matrix. The bridge therefore has strictly positive Dirichlet energy on the remaining nonscalar sector direction. The kernel of a sum of positive forms is the intersection of their kernels, so the \emph{unweighted} base-plus-bridge generator has a positive finite-volume gap $g_*>0$.

Perturb the unweighted sum first. After KMS Hermitization, continuity retains gap $g_*/2$ on a neighborhood independent of $a$. At each fixed $\varepsilon$ there, $-G_{\mathrm{base}}$ and $-G_{\mathrm{bridge}}$ define nonnegative quadratic forms in the same $\rho_\varepsilon$ KMS inner product. Hence, for every $X$ and $0<a\le1$,
\begin{equation}\label{eq:formcompare}
\begin{aligned}
&-\langle X,(G_{\mathrm{base}}+aG_{\mathrm{bridge}})X\rangle_{\rho_\varepsilon}\\
&\qquad\ge -a\langle X,(G_{\mathrm{base}}+G_{\mathrm{bridge}})X\rangle_{\rho_\varepsilon}.
\end{aligned}
\end{equation}
On the KMS-orthogonal complement of $I$, characterized by $\Tr(\rho_\varepsilon X)=0$, this comparison gives normalized gap at least $ag_*/6$ because $S\le3$. In particular,
\begin{equation}\label{eq:upper-mix}
\tmix(\alpha)\le\frac6{ag_*}\log\frac{C_\rho}{\alpha},
\qquad C_\rho=1+\sqrt d\,e^{\beta K_H}.
\end{equation}
This order of perturbation and comparison is important; directly perturbing a gap of order $a$ need not give a neighborhood uniform as $a\downarrow0$.

\subsection{Endpoint mass and absence of a hidden reset}
At $\varepsilon=0$, primitivity of the unweighted sum and $\Pend J_\pm=0$ force a control-changing endpoint component in $K(0)$ by Appendix~\ref{app:controlled}'s endpoint compression. Hence
\begin{equation}\label{eq:q0}
q_0:=\hs{\Pend K(0)}^2>0.
\end{equation}
With $D_b=\beta\norm V R_b/\sqrt2$, a sufficiently small fixed neighborhood gives
\begin{equation}\label{eq:tau-two-sided}
\frac{a q_0}{12}\le\tau(\varepsilon,a)
\le4D_b^2\varepsilon^2+2a.
\end{equation}
For $\varepsilon^2\le a$, Theorem~\ref{thm:mixing} and~\eqref{eq:upper-mix} give the explicit comparison
\begin{equation}\label{eq:matching-constants}
\frac{c_*\log(1/(2\alpha))}{(4D_b^2+3)a}
\le\tmix(\alpha)
\le\frac{6\log(C_\rho/\alpha)}{ag_*}.
\end{equation}
The bounds need not match when $a\ll\varepsilon^2$.

Finally, the conditional Choi covariance~\eqref{eq:choi} has rank at most three. A faithful reset
$\mathcal R_\omega(\sigma)=\omega\Tr\sigma-\sigma$
has conditional covariance positive definite on the $(d^2-1)$-dimensional traceless space. If $\LL=r\mathcal R_\omega+\LL_{\mathrm{other}}$ with $r>0$ and $\LL_{\mathrm{other}}$ GKSL, positivity would force $\rank\mathsf K(\LL)\ge d^2-1>3$. This is impossible. The argument excludes an independent faithful reset, not global noise, nonfaithful components, or effective reset-like relaxation. Appendix~\ref{app:three-jump} supplies the quantitative neighborhood and all estimates.

%% file: sections/discussion.tex
\section{Discussion and limitations}\label{sec:discussion}
The results separate three resources: exact interval support, the magnitude of endpoint noise, and relaxation time. For the positive Ising family, the first resource has the sharp threshold~\eqref{eq:threshold}. With a conserved boundary control, exact primitivity instead requires a full-chain noise component. Near that target, the amount of endpoint noise enters the mixing bound continuously, through $\tau+\varepsilon^2$. The three-jump family attains this joint order in a fixed neighborhood without an independent faithful reset.

These conclusions are compatible with exact quasi-local Gibbs samplers. Chen, Kastoryano, and Gily\'en construct an exact noncommutative sampler~\cite{ckg}; Ding, Li, and Lin prove quasi-locality of their finite-jump construction~\cite{ding}. Nonzero tails, however small, can satisfy our exact-support obstructions. Scandi and Alhambra derive KMS-detailed-balanced dynamics from an explicit system--bath framework and analyze their quasi-locality~\cite{scandi}. We make no microscopic bath-derivation claim: the spatially unrestricted but KMS-constrained coherent correction and its implementation cost are material assumptions here.

Nor does the threshold construction give an efficient large-chain algorithm. Its coefficients are obtained from finite-dimensional interpolation, and the gap $g_*$ in Theorem~\ref{thm:upper} is positive but not bounded uniformly in $n$ or $\beta$. Indeed, Appendix~\ref{app:boundary-speed} shows that a single boundary-supported reservoir with a macroscopically long untouched region has an exponentially growing lower mixing-time bound when $\beta\max_jJ_j$ stays bounded. Exact feasibility and efficient preparation are separate questions.

Several questions remain. We do not construct a primitive sampler with exactly proper-interval jumps for the perturbed targets with $\varepsilon\ne0$; the $\tau=0$ consequence of Theorem~\ref{thm:mixing} is conditional on such a sampler existing. The generic full-chain necessity in Corollary~\ref{cor:control-generic} is within the boundary-control symmetry class, not the entire space of nearest-neighbor Hamiltonians. The three-jump comparison does not settle the regime $a\ll\varepsilon^2$. Quantitative interpolation conditioning, uniform-in-length gaps, and the cost of synthesizing the coherent correction require separate work.

\section{Verification and reproducibility}\label{sec:verification}
Theorems~\ref{thm:ising}--\ref{thm:upper} have analytic proofs in this article. The supplied Lean development verifies only a conditional part of the base-sector/weak-bridge construction: given sector-completion, anticommutation, and modular--Sylvester hypotheses, it proves KMS Dirichlet positivity, a scalar sum-kernel, and existence of a positive fixed-finite-volume gap. Its sector hypotheses are not an all-length physical Ising instantiation. It does not formalize Theorems~\ref{thm:ising}--\ref{thm:mixing}, the uniform perturbation comparison, the endpoint or trace-norm estimates, or reset exclusion. Absence from that formal scope is not absence of the analytic arguments.

The supplement records the 6 November finite replays and the 25 November 2026 local BR12 rebuild for Palomar, a registry of formalized mathematics. The Comparator passed in Lean and NanoDa (an independent Lean proof checker) for the selected conditional theorem and its 14 interfaces. The six-site bridge tail lies below reliable double precision. The proof of $q_0>0$ is analytic.

%% file: appendices/support.tex
\section{Spin support from total positivity}\label{app:support}
This appendix proves the injectivity assertion in Theorem~\ref{thm:ising}. Throughout, supports are supports in the physical spin tensor product. Set $N=2n$ and
\begin{equation}
H_{\mathrm I}=i\sum_{r=1}^{N-1}\gamma_rc_rc_{r+1},\qquad
\gamma_{2j-1}=h_j,\quad\gamma_{2j}=J_j.
\end{equation}
Let $\mathsf A$ be real symmetric tridiagonal with $(\mathsf A)_{r,r+1}=\beta\gamma_r$ and zero diagonal. For
$D=\diag(1,i,\ldots,i^{N-1})$, direct commutation gives
\begin{equation}\label{eq:thermal-majorana}
Mc_jM^{-1}=\sum_iR_{ij}c_i,\qquad R=De^{\mathsf A}D^{-1},\qquad R^{\mathsf T}R=I.
\end{equation}
Consequently, for increasing sets $J,Q$ of the same cardinality $p$,
\begin{equation}\label{eq:exterior}
Mc_JM^{-1}=\sum_{|Q|=p}\det(R_{Q,J})c_Q.
\end{equation}
There are no lower-degree contractions: transformed distinct Majoranas remain orthogonal for the complex bilinear Clifford form. Each $R$ minor differs from its $E=e^{\mathsf A}$ minor only by nonzero row and column phases.

\subsection{Strictly positive ordered minors}
For $1\le p<N$, the $p$th additive compound of $\mathsf A$ is a matrix on increasing $p$-subsets of a path. Its off-diagonal transitions move one occupied site by one step into a vacancy. Their weights are positive, and no reordering sign occurs. This graph is connected, so the compound is irreducible Metzler. Its exponential has all entries strictly positive; those entries are exactly the ordered $p\times p$ minors of $E$. For $p=N$, the determinant is $e^{\Tr\mathsf A}=1$. This is the Jacobi special case of the classical theory~\cite{schwarz}.

In particular, for any fixed set of $q$ columns of $E$, any $q$ distinct rows of that rectangular matrix are linearly independent.

\subsection{Local spin inputs, including odd prefixes}
For an interval $X=[a,a+k-1]$, put $q=2k$, $\ell=2(a-1)$,
$P_\ell=\{1,\ldots,\ell\}$, and $I_X=\{\ell+1,\ldots,\ell+q\}$. Up to phases, a local spin basis consists of
\begin{equation}\label{eq:local-basis}
 c_J\quad(J\subseteq I_X,\ |J|\text{ even}),
 \qquad c_{P_\ell}c_J\quad(J\subseteq I_X,\ |J|\text{ odd}).
\end{equation}
Omit the empty even set for traceless inputs. The prefix in the odd family cancels the Jordan--Wigner string outside $X$. There are $2^{q-1}-1$ nonidentity even inputs and $2^{q-1}$ odd inputs, totaling $4^k-1$.

Each Clifford degree is preserved by~\eqref{eq:exterior}. The even and odd families have different degree parity; different degrees and families cannot cancel. Pauli projection also preserves the degree decomposition, since each Pauli string is one Majorana monomial up to phase.

\subsection{Even sectors: a two-sided contraction argument}
Choose any $2k$-site window containing $X$, possible when $n\ge2k$. Let $w_1,\ldots,w_{4k}$ be its rows of $E_{:,I_X}$. Any $2k$ are independent. An input in a fixed even degree $2\le p\le2k$ defines an alternating $p$-form $\alpha$ on $\C^{2k}$, after absorbing the diagonal phases.

If its forbidden tail vanishes, then
\begin{equation}\label{eq:contract-rows}
\alpha(w_s,w_{r_2},\ldots,w_{r_p})=0,
\quad s\in\{2j-1,2j\},\quad
r_2<\cdots<r_p\in\{2(k+j)-1,\ldots,4k\},
\end{equation}
for $1\le j\le k$. These outputs occupy site $j$ of the window and at least one site at or beyond $j+k$. An even Majorana monomial has physical endpoints at its first and last occupied sites, so the output width exceeds $k$.

Induct on $j$, assuming contraction of $\alpha$ by $w_1,\ldots,w_{2j-2}$ has vanished. Those rows, together with the tail rows in~\eqref{eq:contract-rows}, form a basis of exactly $2k$ vectors. Evaluate the contraction by $w_s$, $s=2j-1$ or $2j$, on every $(p-1)$-fold wedge of this basis. A wedge containing a previously killed vector vanishes by alternation; a wedge consisting only of tail vectors vanishes by~\eqref{eq:contract-rows}. This includes the case when no all-tail wedge exists. Thus both new contractions vanish. After $j=k$, contraction by a basis is zero and $\alpha=0$.

\subsection{Odd interior sectors: a prefix swap}
Suppose both neighboring sites of $X$ exist. Define the ordered set
\begin{equation}
F=\{1,\ldots,\ell-1\}\cup\{\ell+q+1\}.
\end{equation}
For odd $U\subseteq I_X$, select the output $c_{F\cup U}$. All sites before $a-1$ cancel against the odd Jordan--Wigner prefix. Site $a-1$ contains only its first Majorana, and site $a+k$ contains the forced first Majorana at the right neighbor. The physical hull is exactly $[a-1,a+k]$, of width $k+2$, hence forbidden.

Set
\begin{equation}
A_F=E_{F,P_\ell},\qquad
C=E_{I_X,I_X}-E_{I_X,P_\ell}A_F^{-1}E_{F,I_X}.
\end{equation}
Total positivity makes $A_F$ invertible. For odd $|U|=|J|=p$, the block determinant formula gives
\begin{equation}
\det E_{\operatorname{sort}(F\cup U),P_\ell\cup J}
=(-1)^p\det(A_F)\det(C_{U,J}).
\end{equation}
The sign moves the final element of $F$ across $p$ elements of $U$. Taking the full even set $I_X$ instead shows
\begin{equation}
\det(A_F)\det C
=\det E_{\operatorname{sort}(F\cup I_X),P_\ell\cup I_X}>0.
\end{equation}
Thus $C$ and every exterior power $\bigwedge^pC$ are invertible. The selected forbidden outputs already determine each odd input sector injectively. For a singleton interior interval these outputs use three physical sites; no two-site-window assertion is being made for that odd case.

\subsection{Physical boundaries and sharpness}
At the left boundary the prefix is empty. Select $q=2k$ rows $Q=\{2k+1,\ldots,4k\}$. The square matrix $E_{Q,I_X}$ is invertible. Every odd output supported on these rows has a Jordan--Wigner string beginning at site 1 and reaching past site $k$, so it is forbidden. Exterior powers of this matrix prove odd-sector injectivity. Reflection handles the right boundary.

All nonidentity sectors have now been treated, proving~\eqref{eq:injectivity}. When $k\le n<2k$, the linear-Majorana forbidden map for a left boundary interval is instead the $(2n-2k)\times2k$ external-row submatrix of $R$. Total positivity makes its row rank maximal, giving kernel dimension $4k-2n$. This establishes sharpness of the injectivity threshold, but by itself does not construct a KMS-compatible jump; that requires the next appendix.

For the generic corollary, express each forbidden-tail map in a fixed Pauli basis. The entries of its Gram matrix are real analytic in the real Hamiltonian coefficients, and its determinant is nonzero at the Ising witness. The finite product over intervals is therefore nontrivial. The standard zero-set theorem~\cite{mityagin} gives the stated open dense, full-measure complement.

%% file: appendices/ising_construction.tex
\section{A primitive jump at the Ising threshold}\label{app:ising-construction}
Continue the notation of Appendix~\ref{app:support}. Let $U=\spanop\{e_1,\ldots,e_{2k}\}\subset\C^{2n}$ with $k>n/2$. If $l=\sum_ra_rc_r$, modular reversal acts on coefficients as
\begin{equation}
\mathcal J(a)=R\overline a.
\end{equation}
Here $R$ is Hermitian positive, $\overline R=R^{-1}$, and $\mathcal J^2=I$. The compatible supported coefficient space is
\begin{equation}\label{eq:compatible-space}
W=U\cap RU=\{a\in U:R^{-1}a\in U\}.
\end{equation}
This is not the ordinary forward-tail kernel $U\cap R^{-1}U$. Keeping these two spaces distinct avoids reversing the thermal convention.

\subsection{Dimension and absence of a common missing mode}
Set $q=2k$ and $N=2n$. The real Jacobi matrix $\mathsf A$ has simple real eigenvalues $\lambda_1,\ldots,\lambda_N$. Every normalized eigenvector has nonzero first component: the first-row equation and the nonzero off-diagonal entries otherwise force all components to vanish. The Krylov vectors $e_1,\mathsf A e_1,\ldots,\mathsf A^{q-1}e_1$ span $U$, by their triangular support and nonzero leading entries.

After removing the diagonal gauge, a vector in $W$ is represented by polynomials $f,g$ of degree less than $q$ satisfying
\begin{equation}\label{eq:interpolation}
e^{-\lambda_r}f(\lambda_r)=g(\lambda_r),\qquad 1\le r\le N.
\end{equation}
The function space $f(x)+e^{-x}g(x)$ has dimension $2q$ and is an extended Chebyshev space on real intervals~\cite{aldaz}. For the distinct-node statement needed here, an elementary proof suffices. For real coefficients, multiply by $e^x$ and differentiate $q$ times. If the original function had $2q$ distinct zeros, repeated Rolle gives at least $q$ zeros of $e^x(\partial_x+1)^qf$, impossible for a nonzero polynomial $f$ of degree below $q$. The case $f=0$ is immediate. Invertibility at $2q$ real nodes follows; extending a smaller node set to $2q$ proves full row rank for any number at most $2q$. The matrix has real entries, so its rank is unchanged over $\C$.

Thus the solution space of~\eqref{eq:interpolation} has dimension
\begin{equation}\label{eq:dimension}
\dim_\C W=2q-N=4k-2n=:d_0>0.
\end{equation}
Imposing $f(\lambda_r)=0$ also imposes $g(\lambda_r)=0$. Factor both polynomials by $x-\lambda_r$ and remove that node. The same rank argument leaves dimension
$2(q-1)-(N-1)=d_0-1$. Hence no modal coordinate vanishes identically on $W$.

The involution $\mathcal J$ preserves $W$: if $a\in W$, then
$R\overline a=\overline{R^{-1}a}\in U$ and $R^{-1}\mathcal J(a)=\overline a\in U$.
Its fixed space $F$ is a real form of $W$ of real dimension $d_0$. Since $F$ complexifies to $W$, no modal coordinate vanishes identically on $F$ either. The union of the finitely many modal-zero subspaces cannot cover $F$. Choose $a\in F$ with every modal coordinate nonzero.

This choice can be made by a finite algebraic search. Given a real basis $b_1,\ldots,b_{d_0}$ of $F$, consider
$a(t)=\sum_{r=1}^{d_0}t^{r-1}b_r$. The product of its $N$ modal coordinates is a nonzero polynomial of degree at most $N(d_0-1)$. At least one integer $t\in\{0,\ldots,N(d_0-1)\}$ avoids all zeros. This is an existence algorithm, not a conditioning or bit-complexity guarantee.

\subsection{Normalization and canonical completion}
Normalize $a$ to Euclidean norm one. Orthogonality and the CAR give
\begin{equation}
\hs l^2=1,\qquad \{l,l^\dagger\}=2I,\qquad l^\dagger l\le2I.
\end{equation}
Since $a\in F$, the jump is self-reversed and~\eqref{eq:sylvester} gives strict KMS symmetry and faithful stationarity. The operator $Q=l^\dagger l$ is scalar plus quadratic in the Majoranas, and~\eqref{eq:tanh} preserves that sector. The coherent correction can nevertheless contain long spin strings. No locality or implementation cost for it is claimed.

\subsection{Full-spin primitivity}
For completeness, the fixed-algebra argument can be proved in finite dimension. Let $\mathcal N=\ker G$ for any GKSL generator with a faithful stationary state. The dissipation identity is
\begin{equation}
G(X^\dagger X)-G(X^\dagger)X-X^\dagger G(X)
=\sum_a[L_a,X]^\dagger[L_a,X].
\end{equation}
For $X$ in the fixed algebra, its expectation in the faithful stationary state vanishes. Positivity forces $[L_a,X]=0$, and applying the same argument to $X^\dagger$ gives $[L_a^\dagger,X]=0$. The fixed equation then gives $[B,X]=0$. Conversely these commutators imply $G(X)=0$. Hence
$\mathcal N=\{B,L_a,L_a^\dagger\}'$ is a unital $*$-algebra.

The Ces\`aro mean of the Heisenberg semigroup is a unital CP, $\rho$-preserving, $\mathcal N$-bimodule projection onto $\mathcal N$. In its finite-dimensional block decomposition,
\begin{equation}
\mathcal N=\bigoplus_\nu\mathcal B(\mathcal A_\nu)\otimes I_{\mathcal B_\nu},
\qquad
\rho=\bigoplus_\nu\rho_\nu^{\mathcal A}\otimes\tau_\nu^{\mathcal B}.
\end{equation}
The second form follows from bimodularity and preservation of $\rho$. Thus $\mathcal N$ and $\mathcal N'$ are invariant under $X\mapsto\rho^{it}X\rho^{-it}$. This is the fixed-algebra modular invariance used in Ref.~\cite{jtv}; it is not an assertion that the whole KMS generator commutes with modular time.

The jump $l$ belongs to $\mathcal N'$, so all its modular translates do as well. On the linear-Majorana space, $\ad_H$ has $N$ distinct frequencies, proportional to the eigenvalues of $\mathsf A$. Every modal coefficient of $l$ is nonzero. A Vandermonde argument therefore gives
\begin{equation}
\spanop\{l,[H,l],\ldots,\ad_H^{N-1}(l)\}
=\spanop\{c_1,\ldots,c_N\}.
\end{equation}
The Majoranas generate the full spin matrix algebra. Consequently $\mathcal N'=\mathcal B(\C^d)$ and $\mathcal N=\C I$. KMS self-adjointness makes all generator eigenvalues real and nonpositive; the scalar zero mode is simple and every other mode decays. This proves full-spin primitivity and completes Theorem~\ref{thm:ising}.

%% file: appendices/controlled.tex
\section{Controlled targets: quantitative leakage and the classical path}\label{app:controlled}
The mixed-block identity~\eqref{eq:intertwiner} applies to arbitrary complex matrices. Indeed, use $[c,A]=0$ to expand its anticommutator, then substitute $\{c,d_s\}=2r_sI$. If $E=(I-\EE_1)Y$, then $[c,Y]=[c,E]$. With the bulk Hilbert--Schmidt norm of~\eqref{eq:mixed-margin} on $A$, $R_A$, and $E$,
\begin{equation}
2\Delta\norm A_2\le2\norm{R_A}_2
\le4\norm{M_+^{-1}}\norm{M_-}\norm E_2.
\end{equation}
This proves~\eqref{eq:mixed-margin}; exchanging the sectors proves the other orientation.

The Jacobi matrix in~\eqref{eq:response} has edges $\beta h_1,\beta J_1,\ldots,\beta J_{m-1},\beta(h_m+s\lambda)$. The coefficient is $\beta$, not $2\beta$. Its closed-walk expansion proves~\eqref{eq:walk-margin} term by term, including the possibly nonpositive last field in the minus sector. Put
\begin{equation}\label{eq:s0}
K_0=\sum_jh_j+\sum_jJ_j+|b|+\lambda,\qquad
s_0=\frac{d_m}{2e^{\beta K_0}}>0.
\end{equation}
Since both conditional Hamiltonians have norm at most $K_0$, for a control-changing operator $A$ omitting site 1, the two block estimates combine to
\begin{equation}\label{eq:s0-leak}
\hs{\Pend\JJ_{M_0}(A)}\ge s_0\hs A.
\end{equation}
The adjoint in $\JJ$ exchanges the two blocks but changes neither their norms nor the estimate.

\subsection{Positive Choi compression and a defect certificate}
For proper-interval jumps, the endpoint compression of the KMS defect is
\begin{equation}\label{eq:choi-defect}
\frac1dP_{\mathrm{end}}J(\LL-\LL^\sharp)P_{\mathrm{end}}
=-\sum_a|\Pend\JJ_{M_0}(L_a)\rangle_2
\langle\Pend\JJ_{M_0}(L_a)|_2,
\qquad \LL^\sharp=\Gamma_{M_0}\LL^\dagger\Gamma_{M_0}^{-1}.
\end{equation}
Here $P_{\mathrm{end}}$ is the vectorized version of $\Pend$. The trace norm of the compressed Choi output is bounded by the diamond norm. Restricting further to control-changing endpoint components and applying~\eqref{eq:s0-leak} gives the retained quantitative certificate
\begin{equation}\label{eq:defect-flip}
\norm{\LL-\LL^\sharp}_\diamond\ge s_0^2 S_{\mathrm{flip}},
\qquad
S_{\mathrm{flip}}=\frac14\sum_a\hs{[Z_n,L_a]}^2.
\end{equation}
This bounds control-changing strength, not total strength; the allowed jump $Z_n$ is an immediate counterexample to replacing $S_{\mathrm{flip}}$ by $S$.

At exact symmetry each forbidden tail vanishes. A proper jump either omits site $n$, or its control-changing part omits site 1 and is zero by~\eqref{eq:s0-leak}. The zero-energy argument in Section~\ref{sec:control} then also forces $[B,Z_n]=0$. For the stronger statement about unrestricted representations, assume that every control-changing component omits site 1 and compress only to endpoint Pauli strings with last factor $X$ or $Y$. Original changing components and all preserving components vanish under this compression. The same positive-Gram argument forces every changing component to vanish. Hence a primitive representation must contain a changing endpoint component.

\subsection{Symmetry-class genericity and robustness}
For any Hamiltonian commuting with $Z_n$, write its two thermal blocks $M_s(H)$ and consider the linear maps
\begin{equation}
A\longmapsto(I-\EE_1)M_s(H)A M_{-s}(H)^{-1},
\quad A=I_1\otimes A_{\mathrm{rest}},\quad s=+,-.
\end{equation}
Their Gram determinants in fixed matrix bases are real analytic in the nearest-neighbor coefficients. At~\eqref{eq:controlled} both are nonzero. Their product therefore proves Corollary~\ref{cor:control-generic}. This parameter space permits arbitrary nearest-neighbor bulk terms compatible with the control symmetry; it is not the full unconstrained Hamiltonian space.

The margin is also stable under sufficiently small symmetry-preserving changes. If $\norm{H-H_0}\le\eta$, then Duhamel for the exponential of the commutator superoperator bounds the change of each mixed map by
$\beta\eta e^{\beta(K_0+\eta)}$ in Hilbert--Schmidt operator norm. A sufficient condition retaining at least half of $s_0$ is
\begin{equation}
\eta\le\min\left\{\frac1\beta,\frac{s_0}{2\beta e^{\beta K_0+1}}\right\}.
\end{equation}
The factorially small $d_m$ in~\eqref{eq:walk-margin} precludes an assertion of useful size-uniform robustness from this estimate.

\subsection{Width-three classical heat bath}
At $t=0$ in~\eqref{eq:classical-path}, all target terms are diagonal. Fix a site $j$ and a configuration $z$ of its existing nearest neighbors. Let $p_j(s\mid z)>0$, $s\in\{+,-\}$, be its conditional Gibbs probability. Use jumps
\begin{equation}
L_{j,s,t,z}=\sqrt{p_j(s\mid z)}\,|s\rangle\langle t|_j\otimes\Pi_z,
\qquad s,t\in\{+,-\}.
\end{equation}
Each has width at most three. Thermal reversal exchanges $s$ and $t$: the ratio of the two local half-Gibbs weights turns $\sqrt{p_j(s\mid z)}$ into $\sqrt{p_j(t\mid z)}$. The CP noise is therefore modularly closed. Summing $L^\dagger L$ gives $I$ for each site, hence $Q=nI$ and $B=0$. Add positive onsite $Z_j$ dephasing if necessary to make decay of all off-diagonal spin coherences explicit. The remaining diagonal dynamics is an irreducible finite heat-bath chain, so the full sampler is primitive. Centering these jumps preserves the support bound and the generator.

Along the analytic path~\eqref{eq:classical-path}, the two leakage Gram determinants are nonzero at $t=1$. A nontrivial real analytic function has an isolated zero at $0$, if it vanishes there at all. Their product is thus nonzero for all sufficiently small positive $t$. This proves the stated classical-to-noncommuting exact-support discontinuity. It gives neither a uniform radius nor a claim for every $t\in(0,1]$.

%% file: appendices/mixing.tex
\section{Explicit endpoint-to-mixing estimates}\label{app:mixing}
All constants in this appendix refer to one fixed finite target~\eqref{eq:controlled}, one $\beta>0$, and one Hermitian $V$. Choose $\bar\varepsilon>0$ and set
\begin{equation}\label{eq:lower-constants}
\begin{gathered}
v=\norm V,\qquad v_P=\norm{[V,P]},\qquad K=K_0+\bar\varepsilon v,\qquad
R=e^{\beta K},\qquad r_0=e^{\beta K_0},\\
A_0=1+\frac{1+r_0}{s_0},\qquad a_0=\frac{\beta vR}{s_0},\qquad
b_0=\frac{\beta v}{4}R(1+R),\qquad
c_0=\frac{\beta v_P}{2},\qquad u_0=1+2R.
\end{gathered}
\end{equation}
Here $s_0$ is~\eqref{eq:s0}. These constants are deliberately conservative.

\subsection{Uniform sector-flip bound}
For an arbitrary operator $A$, write its control-changing part as
$A^-=(A-Z_nAZ_n)/2$. Then $\hs{[P,A]}=\hs{A^-}$.
Split $A^-=\EE_1A^-+(I-\EE_1)A^-$; the second summand is part of $\Pend A$. At $H_0$, preserving and changing control blocks do not mix under $\JJ_0$. Let $\Pi_{\mathrm{flip,end}}$ retain only endpoint-supported control flips. From~\eqref{eq:s0-leak},
\begin{equation}
s_0\hs{\EE_1A^-}
\le\hs{\Pi_{\mathrm{flip,end}}\JJ_0(A)}+r_0\hs{\Pend A}.
\end{equation}
The adjoint in $\JJ$ is an isometry. Duhamel for
$e^{-(\beta/2)\ad_{H_\varepsilon}}$, using $\norm{\ad_V}_{2\to2}\le2v$, gives
\begin{equation}\label{eq:j-continuity}
\norm{\JJ_\varepsilon-\JJ_0}_{2\to2}\le\beta vR|\varepsilon|,
\qquad |\varepsilon|\le\bar\varepsilon.
\end{equation}
It follows that
\begin{equation}
\hs{A^-}\le s_0^{-1}\hs{\Pi_{\mathrm{flip,end}}\JJ_\varepsilon(A)}
+(1+r_0/s_0)\hs{\Pend A}+a_0|\varepsilon|\hs A.
\end{equation}
Exact centered KMS closure implies
$\sum_a\hs{\Pend\JJ_\varepsilon(L_a)}^2=T$.
Apply the Euclidean triangle inequality across the jump list and use the same bound for the smaller flip projection. This proves~\eqref{eq:flip-bound}. The argument is pointwise in the chosen noise; it does not differentiate any jump family.

\subsection{The coherent contribution is constrained}
Let $W=\sum_a\norm{L_a}^2\le dS$. Also
$\sum_a\norm{[P,L_a]}^2\le dF$. Writing $\mathcal D^*$ for the Heisenberg dissipator and $Q_d=PQP+(I-P)Q(I-P)$, Cauchy--Schwarz gives
\begin{equation}\label{eq:comm-bounds}
\norm{\mathcal D^*(P)}\le dSg,\qquad
\norm{Q-Q_d}\le\norm{[Q,P]}\le2dSg,
\qquad g=A_0\sqrt\tau+a_0|\varepsilon|.
\end{equation}
Denote the canonical Sylvester map by $\mathcal T_M(Q)$. Its integral solution gives
\begin{equation}\label{eq:sylv-bounds}
\norm{\mathcal T_{M_\varepsilon}(Q)}\le\tfrac12R\norm Q,
\qquad
\norm{\mathcal T_{M_\varepsilon}(Q)-\mathcal T_{M_0}(Q)}
\le b_0|\varepsilon|\norm Q.
\end{equation}
For the second bound, subtract the two Sylvester equations, use
$\norm{M_\varepsilon-M_0}\le(\beta v/2)e^{\beta K/2}|\varepsilon|$, and bound the inverse Sylvester map by $e^{\beta K/2}/2$. Because $M_0$ and $Q_d$ commute with $P$, $\mathcal T_{M_0}(Q_d)$ also commutes with $P$. Hence
\begin{equation}
\norm{B_\varepsilon-\mathcal T_{M_0}(Q_d)}
\le dS(Rg+b_0|\varepsilon|),\qquad
\norm{G_\varepsilon(P)}\le dS(u_0g+2b_0|\varepsilon|).
\end{equation}
The irrelevant scalar gauge in $B$ may be fixed when taking this difference. The commutator bound is gauge independent.

\subsection{Dirichlet energy without a commuting cut}
Let $\widehat M=\rho_\varepsilon^{1/2}$. Duhamel and Schatten H\"older show
\begin{equation}\label{eq:thermal-comm}
\norm{[\widehat M,P]}_{\mathrm{HS}}
\le\frac\beta2\norm{[H_\varepsilon,P]}=c_0|\varepsilon|.
\end{equation}
For example, each Duhamel integrand is bounded using Schatten exponents
$2/(1-s),\infty,2/s$; the resulting factor $\sqrt{\Tr e^{-\beta H_\varepsilon}}$ is canceled by normalization. This estimate does not assume $[\rho_\varepsilon,P]=0$.

Stationarity alone gives
\begin{equation}\label{eq:gns}
E_{\mathrm{GNS}}:=-\operatorname{Re}\Tr(\rho_\varepsilon P G_\varepsilon(P))
=\frac12\sum_a\Tr\bigl(\rho_\varepsilon[L_a,P]^\dagger[L_a,P]\bigr)
\le\frac d2Sg^2.
\end{equation}
The KMS energy $E_\varepsilon=-\Tr(\widehat M P\widehat M G_\varepsilon(P))$ is nonnegative, and
\begin{equation}
E_\varepsilon-E_{\mathrm{GNS}}
=\operatorname{Re}\Tr\bigl[(\rho_\varepsilon P-\widehat M P\widehat M)G_\varepsilon(P)\bigr].
\end{equation}
The trace norm of the first factor is at most
$\norm{\widehat M}_{\mathrm{HS}}\norm{[\widehat M,P]}_{\mathrm{HS}}\le c_0|\varepsilon|$.
The coherent estimate therefore proves~\eqref{eq:energy}.

\subsection{From a slow observable to two physical states}
Let $f=P-pI$ with $p=\Tr(\rho_\varepsilon P)$. Direct expansion gives
$\langle f,f\rangle_{\rho_\varepsilon}=v_\varepsilon$ in~\eqref{eq:variance}. For the states~\eqref{eq:physical-states},
\begin{equation}\label{eq:spectral-test}
\Tr\bigl[P e^{t\LL}(\sigma_+-\sigma_-)\bigr]
=\frac{\langle f,e^{tG}f\rangle_{\rho_\varepsilon}}{p(1-p)}
\ge\chi_\varepsilon\exp\left(-\frac{tE_\varepsilon}{v_\varepsilon}\right).
\end{equation}
The inequality is Jensen for the spectral measure of the self-adjoint nonpositive $G$, normalized by $v_\varepsilon$. It remains valid when the semigroup is not primitive. If both evolved inputs are within full trace norm $\alpha$ of one common state, their difference is traceless with norm at most $2\alpha$. A projection distinguishes them by at most $\alpha$. Apply this to~\eqref{eq:spectral-test} with the generator divided by $S$ to obtain~\eqref{eq:sharp-lower}. The Rayleigh quotient gives the gap bound for a primitive semigroup.

For the simplified constants, both $p$ and $1-p$ are at least $e^{-2\beta K}/2$. Set
\begin{equation}
\varepsilon_{\mathrm{mix}}=\min\{\bar\varepsilon,e^{-2\beta K}/(2c_0)\},\qquad
v_*=e^{-4\beta K}/8,
\end{equation}
omitting the second term when $c_0=0$. Then $I_\varepsilon\le e^{-4\beta K}/8$, $v_\varepsilon\ge v_*$, and $\chi_\varepsilon\ge1/2$. Finally, put
\begin{equation}\label{eq:Cstar}
\begin{split}
C_T&=A_0^2+\tfrac12c_0u_0A_0,\\
C_\varepsilon&=a_0^2+\tfrac12c_0u_0A_0+c_0u_0a_0+2c_0b_0,\\
C_*&=d\max\{C_T,C_\varepsilon\},\qquad c_*=v_*/C_*.
\end{split}
\end{equation}
Using $2|\varepsilon|\sqrt\tau\le\varepsilon^2+\tau$ in~\eqref{eq:energy} proves $D_\varepsilon(\tau)\le C_*(\tau+\varepsilon^2)$ and completes Theorem~\ref{thm:mixing}. There is no assertion here for approximate KMS symmetry, freely added coherent transport, zero-temperature nonfaithful states, or size-uniform constants.

%% file: appendices/three_jump.tex
\section{Quantitative bounds for the three-channel construction}\label{app:three-jump}
Theorem~\ref{thm:upper} uses the physical Ising construction of Theorem~\ref{thm:ising}, the mixed-block positivity of Theorem~\ref{thm:control}, and the lower bound of Theorem~\ref{thm:mixing}. This appendix completes its estimates; these dependencies are analytic, not inferred from numerical rank tests.

At $\varepsilon=0$, the canonical base correction is block diagonal and restricts to the two primitive sector completions. The faithful fixed-algebra argument in Appendix~\ref{app:ising-construction} gives commutation with the jumps and their adjoints. Its off-diagonal block argument in Section~\ref{sec:construction} proves
$\Fix G_{\mathrm{base}}(0)=\spanop\{P_+,P_-\}$.
For the normalized bridge,
\begin{equation}
-\langle P_+,G_{\mathrm{bridge}}(0)P_+\rangle_{\rho_0}
=\frac12\Tr\bigl(\rho_0[K(0),P_+]^\dagger[K(0),P_+]\bigr)>0.
\end{equation}
The equality uses $[\rho_0,P_+]=0$. Positivity of the KMS forms shows that their unweighted sum has only the scalar kernel. Its positive gap $g_*$ is a specified finite-matrix spectral quantity, not a chain-uniform estimate.

\subsection{A fixed perturbation neighborhood}
Use $K_H,R_b,\Lambda$ from~\eqref{eq:bridge-normalization}, and write
\begin{equation}
D_b=\frac{\beta vR_b}{\sqrt2},\qquad
D_k=\frac{\beta vR_b}{1+R_b},\qquad
U=\frac{1+R_b}{\sqrt2}.
\end{equation}
Differentiating the thermal similarity, or applying~\eqref{eq:j-continuity}, yields
\begin{equation}\label{eq:jump-continuity}
\norm{N_s(\varepsilon)-J_s}\le D_b|\varepsilon|,\quad
\norm{K(\varepsilon)-K(0)}\le D_k|\varepsilon|,\quad
\norm{N_s(\varepsilon)}\le U.
\end{equation}
For the unweighted generator define
\begin{equation}\label{eq:upper-constants}
\begin{gathered}
W=2U^2+1,\qquad Q_1=4UD_b+2D_k,\qquad G_{\max}=(R_b+2)W,\\
G_1=(R_b+2)Q_1+\tfrac12\beta vR_b(1+R_b)W,\qquad
C_A=R_b(G_1+\beta vG_{\max}),\qquad
C_S=2D_b(U+1/\sqrt2).
\end{gathered}
\end{equation}
The Sylvester integral and its derivative give $\norm{G'_\varepsilon}_{2\to2}\le G_1$ and $\norm{G_\varepsilon}_{2\to2}\le G_{\max}$ for this unweighted sum. Hermitizing with
$\mathcal F_\varepsilon(X)=e^{-\beta H_\varepsilon/4}Xe^{-\beta H_\varepsilon/4}$
gives a Hermitian matrix $-\mathcal F_\varepsilon G_\varepsilon\mathcal F_\varepsilon^{-1}$ whose derivative has norm at most $C_A$. Weyl's bound therefore retains gap $g_*/2$ for $|\varepsilon|\le g_*/(2C_A)$. Equation~\eqref{eq:jump-continuity} also gives
$|S_{\mathrm{base}}(\varepsilon)-1|\le C_S|\varepsilon|$.

Since $q_0>0$ by~\eqref{eq:q0}, a sufficient common radius is
\begin{equation}\label{eq:upper-radius}
\varepsilon_*=
\min\left\{\bar\varepsilon,\varepsilon_{\mathrm{mix}},1,
\frac{g_*}{2C_A},\frac1{2C_S},\frac{\sqrt{q_0}}{2D_k}\right\}.
\end{equation}
Terms with zero derivative-bound denominators are omitted. This radius is independent of $a$. It involves $g_*$ and $q_0$, whose positivity has been proved but whose useful size dependence has not.

\subsection{Strength, tails, and trace-norm convergence}
On this neighborhood $1/2\le S_{\mathrm{base}}\le3/2$ and $\norm{K(\varepsilon)}\le1$. Thus
$1/2\le S(\varepsilon,a)\le5/2<3$ for $0<a\le1$. Along $a=\varepsilon^2$, continuity gives $S\to1$.
The two base endpoint projections vanish at zero, so their total squared tail is at most $2D_b^2\varepsilon^2$. The bridge contributes at most $a$ and at least $aq_0/4$. Division by the strength bounds gives~\eqref{eq:tau-two-sided}.

The positive-form comparison~\eqref{eq:formcompare} and the unweighted gap imply normalized gap at least $ag_*/6$. If $r_{\min}$ is the least eigenvalue of $\rho_\varepsilon$, duality, KMS Cauchy--Schwarz, and Schatten H\"older give
\begin{equation}
\norm{e^{t\LL/S}(\sigma)-\rho_\varepsilon}_1
\le(1+r_{\min}^{-1/2})e^{-ag_*t/6}.
\end{equation}
Indeed, $\norm{\rho_\varepsilon^{-1/4}(\sigma-\rho_\varepsilon)\rho_\varepsilon^{-1/4}}_{\mathrm{HS}}
\le1+r_{\min}^{-1/2}$, while the centered KMS norm of an operator-norm-one test observable is at most one. Since
$r_{\min}\ge e^{-2\beta K_H}/d$, this proves~\eqref{eq:upper-mix}. Combining with~\eqref{eq:tau-two-sided} proves~\eqref{eq:matching-constants}. The final jumps are generally globally dressed, and the bridge has a nonzero endpoint tail even at $\varepsilon=0$.

\subsection{Representation-independent exclusion of a faithful reset}
Equation~\eqref{eq:choi} gives covariance rank at most three. For a faithful density matrix $\omega$, column vectorization gives
\begin{equation}
\mathsf K(\mathcal R_\omega)=\frac1dP_0(I\otimes\omega)P_0.
\end{equation}
This matrix is strictly positive on the traceless subspace. Conditional covariances add under addition of GKSL generators and are positive. Therefore a decomposition
$\LL=r\mathcal R_\omega+\LL_{\mathrm{other}}$, $r>0$, would imply
$\mathsf K(\LL)\ge r\mathsf K(\mathcal R_\omega)$ and rank at least $d^2-1$. Since $n\ge4$, this contradicts rank at most three. The conclusion is about an independently subtractable faithful reset, not about locality or synthesis complexity.

%% file: appendices/boundary_speed.tex
\section{Why the support-optimal boundary sampler can still be slow}\label{app:boundary-speed}
We retain a useful dynamical consequence of the coherent-locality method. Ding, Li, and Lin, Proposition~20~\cite{ding}, establish thermal coherent quasi-locality using real-time locality and a singular thermal kernel. The elementary chain estimate below fixes the constants needed for the present boundary construction; the quasi-locality mechanism itself is not new.

For a nearest-neighbor chain with interaction norms at most $J_*>0$ and arbitrary finite onsite terms, let $Q$ be supported on an interval $I$. Let $I^{(R-1)}$ be its expansion by $R-1$ sites on each available side, and restrict $H$ to that interval. For
$\mathcal T_{\beta,H}(Q)=\frac i2\tanh((\beta/4)\ad_H)Q$, the retained estimate is
\begin{equation}\label{eq:local-completion}
\norm{\mathcal T_{\beta,H}(Q)-\mathcal T_{\beta,H_{I^{(R-1)}}}(Q)}
\le\norm Q f_R(\beta J_*),\qquad
f_R(\theta)=\frac{8\,4^{-R}}{3\pi R}
+\frac2\pi\log\coth\frac{\pi R}{8e\theta},\quad R\ge1.
\end{equation}
To see the constants, grow the restricted real-time evolution one site at a time. Duhamel and the fact that the newly added bond commutes with the evolution truncated one site earlier give the recursion
$E_{b+r}(t)\le2J_*\int_0^{|t|}E_{b+r-1}(s)\,ds$, with first term at most $2J_*|t|\norm Q$. Thus
\begin{equation}
\norm{\tau_t^H(Q)-\tau_t^{H_{I^{(R-1)}}}(Q)}
\le\norm Q\min\left\{2,\ b_{\mathrm{cut}}\sum_{r\ge R}\frac{(2J_*|t|)^r}{r!}\right\},
\qquad b_{\mathrm{cut}}\le2.
\end{equation}
No extensive norm of $H$ or bound on onsite fields enters this recursion. The exact thermal representation is
\begin{equation}
\mathcal T_{\beta,H}(Q)
=\frac1\beta\int_0^\infty
\frac{\tau_t^H(Q)-\tau_{-t}^H(Q)}{\sinh(2\pi t/\beta)}\,dt.
\end{equation}
The odd difference makes the integral finite at zero. Split it at $T=R/(8eJ_*)$. Below $T$, the series in (F.2) is at most $\frac43(2J_*t)^R/R!$. Applying (F.2) at $t$ and $-t$ with $b_{\mathrm{cut}}\le2$, then using $\sinh x\ge x$ and $R!\ge(R/e)^R$, gives the low-time coefficient $8\,4^{-R}/(3\pi R)$ in~\eqref{eq:local-completion}. Above $T$, integrate the trivial bound and use
$\int_T^\infty dt/\sinh(2\pi t/\beta)=(\beta/(2\pi))\log\coth(\pi T/\beta)$.
The two contributions are bounded by the two terms in~\eqref{eq:local-completion}.

Now take a single strict-KMS jump $l$ supported in the first $k<n$ sites and $R=n-k$. Its canonical correction is $\mathcal T_{\beta,H}(l^\dagger l)$. The truncated correction in~\eqref{eq:local-completion} omits the last site, as does the noise. The corresponding valid GKSL semigroup leaves that site untouched, and its generator differs from the actual generator in diamond norm by at most $2\norm l^2 f_R(\beta J_*)$. Two product inputs orthogonal on the last site remain at trace-norm distance two under the truncated evolution. Duhamel between CPTP semigroups therefore implies
\begin{equation}
 t_{\mathrm{common}}(\alpha)\ge
 \frac{1-\alpha}{2\norm l^2f_R(\beta J_*)},\qquad 0<\alpha<1.
\end{equation}
For the normalized jump in Theorem~\ref{thm:ising}, $S=1$ and $\norm l^2\le2$, so
\begin{equation}\label{eq:ising-slow}
\tmix(\alpha)\ge\frac{1-\alpha}{4f_R(\beta J_*)}.
\end{equation}
At minimum support $R=\lceil n/2\rceil-1$. If $\beta J_*$ remains bounded, $f_R$ decreases exponentially with $R$, giving an exponential-in-length lower time scale for this one-boundary architecture. The conclusion does not supply a matching upper bound or rule out faster arrangements of multiple large jumps. For $R=0$ the argument is inapplicable; for $J_*=0$ the completion is exactly confined and should be treated separately.

%% file: sections/endmatter.tex
\section*{Research method and contributions}\label{sec:contributions}
Mark Gladden directed the AbPh research and manuscript project through EQP AI. AI systems contributed substantively to hypothesis generation, derivations, proof drafts, programming, literature comparison, critical review, Lean development, and writing. The retained mathematical record, rather than narrative hypothesis-generation material, supplies the evidence for the article.

The repeated research, critic, blind-review, and scoped formalization passes are internal controls, not external human peer review. The independent AI review dated 6 November 2026 added literature comparisons and clarified established arguments. The AP1 editorial refinement of 7 November 2026 makes the KMS form comparison and evidence provenance explicit. Neither claims new scientific strengthening; AP1 adds no formal coverage. Complete human/AI effort and computational-resource totals are not established by the supplied record. The companion preserves the historical review and replay records separately from the AP1 document-build and source-integrity records.

\section*{Acknowledgments and availability}
The author acknowledges the cited researchers and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. The manuscript source archive contains the editable article and figures. The public formal verification records are linked below.